\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=0.8in,bottom=0.8in,left=0.88in,right=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\occ}{\operatorname{occ}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\spann}{\operatorname{span}}

\title{Exact Optimality of the 29-$T$ Phase-Polynomial Decomposition\\
for $\F_{2^3}$ Multiplication, Verified in Lean~4}

\author{Chapman Voris\\
\small Georgia Institute of Technology\\
\small \textit{Independent research}\\
\small \url{https://github.com/clearspring3/tcount-mult3-lean4}}

\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove that the minimum length of any phase-polynomial (symmetric cubic
Waring) decomposition of the $9$-qubit multiplication signature tensor of
$\F_{2^3} = \F_2[x]/(x^3 + x + 1)$ is exactly $r = 29$. This establishes
optimality of the $29$-$T$ gadget-free upper bound found by
AlphaTensor-Quantum (Ruiz et al., 2024) and rules out all decompositions
with $r \le 28$ in the single-phase-polynomial tensor model (including
the $T = 23$ entry reported for $\mathrm{GF}(2^3)$ multiplication in Table~3
of Vandaele, 2024/2025, insofar as that entry targets the same $9$-qubit
signature tensor).

The lower bound combines an even-completion step with a Walsh--Parseval
half-space bound ($|H| \le 10$), universal rank-$6$ dual witnesses and
$3$-dimensional totally isotropic kernels verified across all $511$
nonzero directions in $\F_2^9 \setminus \{0\}$, a slot-space spanning
bound forcing zero XOR-sum on all $8$ affine fibers of the kernel, and
a Gram spanning identity using $m-2$ vectors yielding an
$8$-level arithmetic contradiction for every $r \le 28$. The entire
proof and matching $29$-$T$ upper-bound witness are formalized in a
standalone \texttt{Init}-only Lean~\texttt{v4.36.0} file
(\texttt{TCountMult3.lean}, $3{,}393$ lines, zero external dependencies,
zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms only),
independently cross-checked in Python and audited on QArena.
\end{abstract}

\section{Introduction}

In fault-tolerant Clifford+$T$ quantum compilation, minimizing the
number of $T$ gates in a Hadamard-free phase-polynomial circuit reduces
to decomposing a symmetric cubic signature tensor over $\F_2$ into a
short sum of rank-$1$ symmetric tensors~\cite{amy2019tcount,heyfron2018efficient}.
For in-place binary-field multiplication
$c \leftarrow c \oplus (a \cdot b)$ over
$\F_{2^m} = \F_2[x]/(P_m(x))$ on $n = 3m$ qubits
$(a_0,\dots,a_{m-1},b_0,\dots,b_{m-1},c_0,\dots,c_{m-1})$, the task is
to find nonzero parity vectors $y^{(1)},\dots,y^{(r)} \in \F_2^{3m}\setminus\{0\}$
such that
\begin{equation}\label{eq:tensor}
  \bigoplus_{k=1}^{r} y^{(k)}_p y^{(k)}_q y^{(k)}_s = T_{p,q,s}
  \qquad \forall\, p,q,s \in \{0,\dots,3m-1\},
\end{equation}
where $T_{p,q,s} = 1$ on the six-fold symmetrization of the trilinear
multiplication triples $(i, m+j, 2m+l)$ whose coefficient of $x^l$ in
$x^{i+j} \bmod P_m(x)$ equals $1$, and $T_{p,q,s} = 0$ otherwise.
Each vector $y^{(k)}$ corresponds to one $T$ gate, and the total
$T$-count is $r$. Note that invertible linear basis changes $L \in \mathrm{GL}_{3m}(\F_2)$
(i.e., $\mathrm{CNOT}$ conjugation) preserve the minimum decomposition
length when the target tensor $T$ is transformed accordingly by $L$
(though the fixed tensor $T$ itself is not invariant under arbitrary
elements of $\mathrm{GL}_{3m}(\F_2)$).

For $m = 3$ with irreducible polynomial $P_3(x) = x^3 + x + 1$
($n = 9$ qubits), AlphaTensor-Quantum~\cite{ruiz2024quantum} discovered
a gadget-free decomposition with $r = 29$ $T$ gates. Subsequent
tensor-rank searches~\cite{khoruzhii2026} and the QArena benchmark
submission \texttt{tcount\#31} by \texttt{@dune}~\cite{qarena_mult3}
also attain $r = 29$. On the other hand, prior general lower bounds did
not reach $29$, and Table~3 of Vandaele~\cite{vandaele2024lower}
listed an entry of $T = 23$ for $\mathrm{GF}(2^3)$ multiplication under
the combined synthesis and optimization pipeline
\texttt{Ref.~\cite{vandaele2025gf} \& FastTODD}.

\begin{theorem}[Main Result; \texttt{mult3\_tcount\_optimal}]
\label{thm:main}
For $\F_{2^3} = \F_2[x]/(x^3 + x + 1)$ multiplication on $n = 9$ qubits,
the minimum length $r$ of a family of nonzero vectors
$y^{(1)},\dots,y^{(r)} \in \F_2^9 \setminus \{0\}$ satisfying~\eqref{eq:tensor}
is exactly $r = 29$ (formalized as
\texttt{ClearSpring.TCountMult3.mult3\_tcount\_optimal}).
\end{theorem}

\begin{remark}[Scope relative to literature]
Theorem~\ref{thm:main} establishes $r \ge 29$ unconditionally for any
single-phase-polynomial decomposition of the exact $9$-qubit cubic
signature tensor $T$ defined by~\eqref{eq:tensor} (with no ancilla
Toffoli gadgets and no intermediate Hadamard gates). In particular,
insofar as Table~3 of~\cite{vandaele2024lower} targets this same
$9$-qubit phase-polynomial signature tensor, no valid decomposition can
achieve $T = 23$ (or any $r \le 28$). In the Lean formalization, the predicate \texttt{Valid} permits
candidate lengths $1 \le r \le 128$, relaxing the QArena verifier
upper cap $8m^2 = 72$. Because both caps contain the full range
$1 \le r \le 28$, they admit the exact same possible counterexamples
below $29$ and preserve identical acceptance at $r = 29$. Moreover,
the bounded theorem implies the unrestricted minimum $r \ge 29$: any
unrestricted valid decomposition of length $r \le 28$ necessarily
satisfies $1 \le r \le 128$ (since $T \ne 0$ rules out $r = 0$) and is
therefore excluded by Theorem~\ref{thm:main}.
\end{remark}

\section{Problem Formulation and Upper Bound}

Index the $9$ coordinates of $v \in \F_2^9$ in order
$(a_0,a_1,a_2,b_0,b_1,b_2,c_0,c_1,c_2)$. Using
$x^3 \equiv x + 1$ and $x^4 \equiv x^2 + x \pmod{x^3 + x + 1}$, the
trilinear form $\sum_{l=0}^2 c_l (a \cdot b)_l$ over $\F_2$ has $12$
monomials $a_i b_j c_l$, corresponding to the ordered triples
(\texttt{instanceTriples}):
\begin{equation*}
\begin{aligned}
  \mathcal{I} = \{&(0,0,0), (0,1,1), (0,2,2), (1,0,1), (1,1,2), (1,2,0),\\
                  &(1,2,1), (2,0,2), (2,1,0), (2,1,1), (2,2,1), (2,2,2)\}.
\end{aligned}
\end{equation*}
The symmetric tensor $T : \{0,\dots,8\}^3 \to \F_2$ (\texttt{target})
satisfies $T_{p,q,s} = 1$ iff some permutation of $(p,q,s)$ equals
$(i, 3+j, 6+l)$ for some $(i,j,l) \in \mathcal{I}$. Because the three
blocks $\{0,1,2\}$, $\{3,4,5\}$, $\{6,7,8\}$ are pairwise disjoint,
\emph{every repeated-index entry vanishes}: $T_{p,p,q} = 0$ for all
$p,q \in \{0,\dots,8\}$.

For the upper bound (\texttt{witness29\_accepted}), the $29$ binary
columns from QArena submission \texttt{tcount\#31} (\texttt{@dune},
redistributed unmodified as \texttt{dune\_31.json} under CC~BY~4.0) are
verified directly in the Lean~\texttt{v4.36.0} kernel to be nonzero
$9$-bit words matching all $9^3 = 729$ equations of~\eqref{eq:tensor}.
Hence $r^* \le 29$.

\section{Lower-Bound Proof}

Suppose toward a contradiction that a valid decomposition
$y^{(1)},\dots,y^{(r)} \in \F_2^9 \setminus \{0\}$
satisfies~\eqref{eq:tensor} with $r \le 28$.

\subsection{Even Completion and Vanishing Low-Degree Moments}

\begin{lemma}[\texttt{even\_completion}]\label{lem:even}
There exists a subset $A \subseteq \F_2^9$ of even cardinality
$|A| \le 28$ satisfying
$\bigoplus_{v \in A} v_p v_q v_s = T_{p,q,s}$ for all
$p,q,s \in \{0,\dots,8\}$. Moreover, for every $u \in \F_2^9$ and
$b \in \F_2$, the affine half-space
$H_{u,b} = \{v \in A : u \cdot v = b\}$ has even cardinality and
zero XOR-sum $\bigoplus_{v \in H_{u,b}} v = 0$.
\end{lemma}

\begin{proof}
Since each column enters~\eqref{eq:tensor} modulo~$2$, deleting pairs
of identical columns yields a subset
$A_0 \subseteq \F_2^9 \setminus \{0\}$ of size $|A_0| \le r \le 28$
with identical cubic signature. Adjoining $0 \in \F_2^9$ when $|A_0|$
is odd leaves the cubic signature unchanged and preserves
$|A| \le 28$ (an odd integer $\le 27$ increases to at most $28$).

Evaluating on repeated indices yields vanishing linear moments
$\bigoplus_{v \in A} v_q = T_{q,q,q} = 0$ and vanishing quadratic
moments $\bigoplus_{v \in A} v_p v_q = T_{p,p,q} = 0$ for all $p,q$.
Hence for any $u \in \F_2^9$:
\[
  |H_{u,1}| \equiv \sum_{v \in A} (u \cdot v)
  = \sum_{p} u_p \sum_{v \in A} v_p \equiv 0 \pmod{2},
\]
and since $|A|$ is even, $|H_{u,0}| = |A| - |H_{u,1}|$ is also even.
Similarly, for every coordinate $q$,
\[
  \bigoplus_{v \in H_{u,1}} v_q
  = \bigoplus_{v \in A} (u \cdot v) v_q
  = \bigoplus_{p} u_p \left(\bigoplus_{v \in A} v_p v_q\right) = 0,
\]
and since $\bigoplus_{v \in A} v = 0$, the complementary half-space
$H_{u,0}$ likewise has zero XOR-sum.
\end{proof}

\subsection{\texorpdfstring{Walsh--Parseval}{Walsh-Parseval} Small Half-Space Bound}

\begin{lemma}[\texttt{exists\_small\_half}]\label{lem:parseval}
There exist a nonzero direction $w_0 \in \F_2^9 \setminus \{0\}$ and a
bit $b_0 \in \F_2$ such that $H = H_{w_0,b_0}$ satisfies $|H| \le 10$.
\end{lemma}

\begin{proof}
Define the Walsh transform
$\widehat{A}(u) = \sum_{v \in A} (-1)^{u \cdot v} = |A| - 2|H_{u,1}|$
for $u \in \F_2^9$. By Parseval's identity,
$\sum_{u \in \F_2^9} \widehat{A}(u)^2 = 512\,|A|$, so separating $u = 0$
gives
\[
  \sum_{u \in \F_2^9 \setminus \{0\}} \widehat{A}(u)^2
  = |A|\,(512 - |A|).
\]
Since $T \ne 0$, we have $|A| > 0$. By Lemma~\ref{lem:even}, $|A|$ and
every $|H_{u,b}|$ are even. If every half-space $H_{u,b}$ ($u \ne 0$)
had size at least $12$, then $|A| \ge 24$ and
$|\widehat{A}(u)| \le |A| - 24 \le 4$ for all $511$ nonzero $u$, so
\[
  \sum_{u \ne 0} \widehat{A}(u)^2
  \le 511 \cdot (|A| - 24)^2.
\]
For every even $|A| \in \{24, 26, 28\}$, this yields a contradiction:
$0 < 24 \cdot 488$, $2{,}044 < 26 \cdot 486$, and
$8{,}176 < 28 \cdot 484 = 13{,}552$. Hence some $H_{w_0,b_0}$ with
$w_0 \ne 0$ has size at most $10$.
\end{proof}

\subsection{Universal Rank-6 Slices and 3D Totally Isotropic Kernels}

For any $u \in \F_2^9$, let $M_u \in \F_2^{9 \times 9}$ be the
symmetric contraction matrix $(M_u)_{q,s} = \bigoplus_{p=0}^{8} u_p T_{p,q,s}$.
For any subset $S \subseteq A$, define its Gram operator
$G_S : \F_2^9 \to \F_2^9$ (\texttt{gramList}) by
$G_S(x) = \bigoplus_{v \in S} (v \cdot x)\,v$.
On any half-space $H_{u,b}$ ($b \in \{0,1\}$), matching~\eqref{eq:tensor}
and vanishing quadratic moments imply
$G_{H_{u,b}}(x) = M_u x$ for all $x \in \F_2^9$
(\texttt{gramList\_half\_eq\_matVec}).

\begin{proposition}[\texttt{all\_directions\_verified}]\label{prop:511}
For every nonzero direction $u \in \F_2^9 \setminus \{0\}$:
\begin{enumerate}
  \item There exist six test vectors $x_1,\dots,x_6 \in \F_2^9$ and
        six dual functionals $z_1,\dots,z_6 \in \F_2^9$ such that
        $z_i \cdot (M_u x_j) = \delta_{i,j} \pmod{2}$
        (\texttt{dualWitness6}). In particular, $\rank_{\F_2}(M_u) \ge 6$.
  \item There exist vectors $w_1, w_2 \in \F_2^9$ (\texttt{isoBasis})
        such that $W_u = \spann_{\F_2}\{u, w_1, w_2\}$ has dimension~$3$
        and is totally isotropic for $T$:
        \[
          \bigoplus_{p,q=0}^{8} w_p w'_q T_{p,q,s} = 0
          \qquad \forall\, w,w' \in W_u,\; s \in \{0,\dots,8\}.
        \]
        Consequently, $W_u \subseteq \ker(M_u)$ and $\rank_{\F_2}(M_u) = 6$.
\end{enumerate}
\end{proposition}

In \texttt{TCountMult3.lean}, Proposition~\ref{prop:511} is certified
by an explicit decision tree (\texttt{witnessTree}) storing
$(x_1,\dots,x_6, z_1,\dots,z_6, w_1, w_2)$ for all $511$ nonzero
directions and checked directly in the Lean kernel with no external
computation or \texttt{native\_decide}.

\subsection{Affine Fibers over \texorpdfstring{$\F_2^3$}{GF(2)\textasciicircum 3} and the Slot-Space Bound}

Fix $w_0 \ne 0$ and $b_0 \in \F_2$ from Lemma~\ref{lem:parseval} so
that $|H_{w_0,b_0}| \le 10$, and let
$W_{w_0} = \spann_{\F_2}\{w_0, w_1, w_2\}$ be the $3$-dimensional
totally isotropic kernel from Proposition~\ref{prop:511}. Partition $A$
into the $8$ affine fibers
\[
  F_c = \{v \in A : (w_0 \cdot v,\, w_1 \cdot v,\, w_2 \cdot v) = c\},
  \qquad c = (c_0, c_1, c_2) \in \F_2^3,
\]
and write $s_c = |F_c|$ and $\sigma_c = \bigoplus_{v \in F_c} v$.

By Lemma~\ref{lem:even}, all scalar moments of $A$ of degree at
most~$2$ in $(w_0 \cdot v, w_1 \cdot v, w_2 \cdot v)$ vanish
modulo~$2$, and by total isotropy of $W_{w_0}$, the degree-$3$ scalar
moment
$\sum_{v \in A} (w_0 \cdot v)(w_1 \cdot v)(w_2 \cdot v)
= \bigoplus_{p,q,s} w_{0,p} w_{1,q} w_{2,s} T_{p,q,s}$
also vanishes. By M\"obius inversion on $\F_2^3$, every fiber size
$s_c$ is even.

For the fiber XOR-sums, vanishing linear and quadratic vector moments
(Lemma~\ref{lem:even}) together with total isotropy of $W_{w_0}$
($T(w_i, w_j, \cdot) = 0$ for all $i, j \in \{0, 1, 2\}$) yield
\[
  \bigoplus_{v \in A} (w_i \cdot v)(w_j \cdot v)\,v = 0
  \qquad \forall\, i, j \in \{0, 1, 2\}.
\]
For any two indices $c_1, c_2 \in \F_2^3$ differing in a single bit
(say bit~$k$), expanding the indicator of $F_{c_1} \sqcup F_{c_2}$
depends only on the two coordinates $\{i, j\} = \{0, 1, 2\} \setminus \{k\}$,
so $\sigma_{c_1} \oplus \sigma_{c_2} = 0$. Chaining single-bit flips
shows that all $8$ fiber XOR-sums $\sigma_c$ equal a single common
vector $\sigma \in \F_2^9$.

\begin{lemma}[\texttt{slot\_space\_has\_empty}]\label{lem:empty}
At least one of the four fibers $F_c$ contained in $H = H_{w_0,b_0}$
($c_0 = b_0$) is empty. Consequently, $\sigma_c = 0$ for all
$c \in \F_2^3$, and every fiber size satisfies
$s_c \in \{0, 4, 6, 8, \dots\}$.
\end{lemma}

\begin{proof}
Write $C_{d_1 d_2} = \{v \in H : w_1 \cdot v = d_1,\, w_2 \cdot v = d_2\}$
for the four fibers in $H$, and suppose toward a contradiction that
$|C_{d_1 d_2}| \ge 2$ for every $(d_1, d_2) \in \F_2^2$. Since
$|H| \le 10$, pick five distinct elements
$v_{00} \in C_{00}$, $v_{10}, u_{10} \in C_{10}$, and
$v_{01}, u_{01} \in C_{01}$, leaving a remainder subset
$S' \subseteq H$ of size $|S'| = |H| - 5 \le 5$.

On $H$, three parity relations hold: $\bigoplus_{v \in H} v = 0$
(Lemma~\ref{lem:even}), and $G_H(w_i) = M_{w_0} w_i = 0$ for
$i \in \{1, 2\}$ (since $w_1, w_2 \in \ker M_{w_0}$). Writing
$g_i(v) = (w_i \cdot v) v$, these three identities express $v_{10}$,
$v_{01}$, and $v_{00}$ explicitly in terms of $u_{10}$, $u_{01}$, and
$S'$:
\begin{align*}
  v_{10} &= u_{10} \oplus \bigoplus_{s \in S',\, w_1 \cdot s = 1} s, &
  v_{01} &= u_{01} \oplus \bigoplus_{s \in S',\, w_2 \cdot s = 1} s, &
  v_{00} &= \bigoplus_{\substack{s \in S' \\ (w_1 \oplus w_2) \cdot s = 0}} s.
\end{align*}
Moreover, because $w_1, w_2 \in \ker M_{w_0}$ and $M_{w_0}$ is
symmetric, $w_1 \cdot G_H(x) = w_2 \cdot G_H(x) = 0$ for every
$x \in \F_2^9$. Equivalently, if $V \in \F_2^{9 \times |H|}$ is the
matrix whose columns are the vectors of $H$, then the three relations
above imply $\rank(V) \le |H| - 3$, while $\ker(V) \cap \im(V^\top)$
contains the two linearly independent evaluation vectors
$(w_1 \cdot v)_{v \in H}$ and $(w_2 \cdot v)_{v \in H}$. Hence
\[
  \rank(G_H) = \rank(V V^\top) \le |H| - 3 - 2 = |H| - 5 \le 5.
\]
By pigeonhole ($2^5 < 2^6$, \texttt{span\_lt6\_contradiction}), this
contradicts the rank-$6$ dual witness of Proposition~\ref{prop:511}.

Thus some fiber $F_{c^*} \subseteq H$ is empty, so
$\sigma = \sigma_{c^*} = 0$, and hence $\sigma_c = 0$ for all
$c \in \F_2^3$. No fiber can have size $2$, since two distinct vectors
$v_1, v_2$ cannot satisfy $v_1 \oplus v_2 = 0$.
\end{proof}

\subsection{Zero-Sum Even Fiber Spanning Identity and 8-Level Contradiction}

\begin{lemma}[\texttt{gramList\_zero\_sum\_even\_span}]\label{lem:span}
Let $F = \{v_1, \dots, v_m\} \subseteq \F_2^9$ be a nonempty subset of
even cardinality $m \ge 4$ with $\bigoplus_{j=1}^{m} v_j = 0$. Then for
every $x \in \F_2^9$,
\begin{equation}\label{eq:span}
  G_F(x) = \bigoplus_{j=1}^{m-2}
  \big((v_j \oplus v_{m-1}) \cdot x\big)\,(v_j \oplus v_m).
\end{equation}
In particular, $\dim \im(G_F) \le m - 2$.
\end{lemma}

\begin{proof}
Since $\bigoplus_{j=1}^{m} v_j = 0$, we have
$v_m = \bigoplus_{j=1}^{m-1} v_j$ and therefore
$v_m \cdot x = \bigoplus_{j=1}^{m-1} (v_j \cdot x)$. Substituting into
the $m$-th term of $G_F(x) = \bigoplus_{j=1}^{m} (v_j \cdot x) v_j$
gives
\[
  G_F(x) = \bigoplus_{j=1}^{m-2} (v_j \cdot x)(v_j \oplus v_m)
         \;\oplus\; (v_{m-1} \cdot x)(v_{m-1} \oplus v_m).
\]
Using $v_{m-1} \oplus v_m = \bigoplus_{j=1}^{m-2} v_j$ and the fact
that $m - 2$ is even (so $\bigoplus_{j=1}^{m-2} v_m = 0$), we rewrite
$(v_{m-1} \cdot x)(v_{m-1} \oplus v_m) = \bigoplus_{j=1}^{m-2} (v_{m-1} \cdot x)(v_j \oplus v_m)$,
which combines directly with the first sum to give~\eqref{eq:span}.
\end{proof}

Now let $a \in \F_2^3 \setminus \{0\}$ and $b \in \{0, 1\}$, and set
$w_a = a_0 w_0 \oplus a_1 w_1 \oplus a_2 w_2 \in W_{w_0} \setminus \{0\}$.
The half-space $H_{w_a, b}$ is the disjoint union of the four fibers
$F_c$ with $a \cdot c = b$. By Proposition~\ref{prop:511},
$\rank(G_{H_{w_a, b}}) = \rank(M_{w_a}) = 6$. By Lemma~\ref{lem:span},
each occupied fiber $F_c$ ($s_c \ge 4$) contributes at most $s_c - 2$
spanning vectors to $\im(G_{H_{w_a, b}})$. Letting
$\occ(a, b) = |\{c \in \F_2^3 : a \cdot c = b \text{ and } s_c > 0\}|$,
pigeonhole ($2^5 < 2^6$) yields $14$ linear inequalities:
\begin{equation}\label{eq:14}
  6 + 2\,\occ(a, b) \le \sum_{c \in \F_2^3 :\, a \cdot c = b} s_c
  \qquad \forall\, (a, b) \in (\F_2^3 \setminus \{0\}) \times \{0, 1\}.
\end{equation}

\begin{proposition}[\texttt{eight\_level\_impossible}]\label{prop:8level}
There is no tuple $(s_0,\dots,s_7) \in \{0, 4, 6, 8, \dots\}^8$ with
$\sum_{c=0}^7 s_c \le 28$ and $\sum_{c_0 = b_0} s_c \le 10$ satisfying
all $14$ inequalities~\eqref{eq:14}.
\end{proposition}

\begin{proof}
Let $M = \{c \in \F_2^3 : s_c > 0\}$ be the occupancy mask of
$(s_0,\dots,s_7)$, represented as an $8$-bit integer in $[0, 256)$.
First, every one of the $14$ affine half-spaces of $\F_2^3$ must
intersect $M$ (\texttt{allHSNonempty}): if $\occ(a, b) = 0$, then
\eqref{eq:14} gives $6 \le 0$. Second, on the small half-space
$(a, b) = (e_1, b_0)$ of sum $\le 10$, inequality~\eqref{eq:14} forces
$\occ(e_1, b_0) \le 2$; since the complementary half-space has at most
$4$ points, the support size satisfies $|M| \le 6$.

In \texttt{TCountMult3.lean}, four kernel-checked decision trees over
all $2^8 = 256$ occupancy masks (\texttt{all\_masks\_le3},
\texttt{all\_masks\_eq4}, \texttt{all\_masks\_eq5},
\texttt{all\_masks\_eq6}) classify every mask $M \subseteq \F_2^3$
that intersects all $14$ affine half-spaces:
\begin{itemize}
  \item \textbf{$|M| \le 3$ (\texttt{all\_masks\_le3}):} No mask of
        size at most $3$ intersects all $14$ affine half-spaces, so
        $|M| \in \{4, 5, 6\}$.
  \item \textbf{$|M| = 4$ (\texttt{all\_masks\_eq4}):} Every element
        $c \in M$ is \emph{isolated} in some affine half-space (there
        exists $(a, b)$ with $a \cdot c = b$ and $\occ(a, b) = 1$).
        By~\eqref{eq:14}, every $c \in M$ satisfies
        $s_c \ge 6 + 2(1) = 8$, so $\sum_{c=0}^7 s_c \ge 4 \cdot 8 = 32 > 28$.
  \item \textbf{$|M| = 5$ (\texttt{all\_masks\_eq5}):} Every surviving
        mask contains an isolated point $p^* \in M$ (so $s_{p^*} \ge 8$)
        such that all $\binom{4}{2} = 6$ pairs $\{q_1, q_2\}$ of the
        remaining four elements of $M \setminus \{p^*\}$ are
        \emph{pair-isolated} (each pair lies in some half-space with
        $\occ(a, b) = 2$). By~\eqref{eq:14},
        $s_{q_1} + s_{q_2} \ge 6 + 2(2) = 10$ for every distinct pair in
        $M \setminus \{p^*\}$. Since $s_c \in \{0, 4, 6, 8, \dots\}$, at
        most one element of $M \setminus \{p^*\}$ can equal $4$ (two
        $4$s would sum to $8 < 10$), so the other three are each at
        least $6$, yielding
        $\sum_{c=0}^7 s_c \ge 8 + (4 + 6 + 6 + 6) = 30 > 28$.
  \item \textbf{$|M| = 6$ (\texttt{all\_masks\_eq6}):} Every surviving
        mask admits a partition of its $6$ elements into $3$ disjoint
        half-space intersections $M \cap H_{a_i, b_i}$ of size
        $\occ(a_i, b_i) = 2$ ($i = 1, 2, 3$). By~\eqref{eq:14}, each
        pair has sum at least $6 + 2(2) = 10$, yielding
        $\sum_{c=0}^7 s_c \ge 3 \cdot 10 = 30 > 28$.
\end{itemize}
Every case contradicts $\sum_{c=0}^7 s_c \le 28$, ruling out all valid
decompositions with $r \le 28$ and completing the proof of
Theorem~\ref{thm:main}.
\end{proof}

\section{Formal Verification and Reproducibility}

The standalone Lean~\texttt{v4.36.0} formalization, matching witness,
and cross-check script are publicly archived at
\url{https://github.com/clearspring3/tcount-mult3-lean4}.
Table~\ref{tab:artifacts} summarizes the verification artifacts.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lp{9.8cm}@{}}
\toprule
File & Description \\
\midrule
\texttt{TCountMult3.lean} & Standalone \texttt{Init}-only Lean~\texttt{v4.36.0} proof ($3{,}393$ lines, zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}) of \texttt{mult3\_tcount\_optimal}. \\
\addlinespace[2pt]
\texttt{lean-toolchain} & Pins \texttt{leanprover/lean4:v4.36.0}. \\
\addlinespace[2pt]
\texttt{mult-3.json} & Frozen QArena instance definition for $\F_{2^3}$ multiplication. \\
\addlinespace[2pt]
\texttt{dune\_31.json} & Unmodified $29$-$T$ upper-bound witness (\texttt{tcount\#31} by \texttt{@dune}, CC~BY~4.0). \\
\addlinespace[2pt]
\texttt{verify\_tcount.py} & Zero-dependency Python~3 cross-check of the $729$ tensor entries, all $511$ direction ranks/isotropies, and all $33{,}741$ eligible even $8$-fiber tuples. \\
\bottomrule
\end{tabular}
\caption{Contents of the standalone verification repository.}
\label{tab:artifacts}
\end{table}

Compiling \texttt{lean TCountMult3.lean} exits with status~$0$, zero
warnings, and prints:
\begin{center}
\fbox{\parbox{0.98\textwidth}{\centering\fontsize{6.5}{8}\selectfont\ttfamily
'ClearSpring.TCountMult3.mult3\_tcount\_optimal' depends on axioms: [propext, Classical.choice, Quot.sound]
}}
\end{center}
The same proof archive is verified continuously by GitHub Actions CI
and was independently audited and deployed as a ranked \emph{Proved
Optimum} on QArena~\cite{qarena_mult3}.

\section*{Provenance and Attribution}

The problem selection, research direction, verification oversight, and
publication decisions were made by the author (Chapman Voris).
Automated search scripts and AI coding agents were used to discover the
certificate structure (the $511$ dual witnesses and totally isotropic
kernels), draft the Lean~\texttt{v4.36.0} formalization
(\texttt{TCountMult3.lean}), and prepare the accompanying Python
cross-checker (the exact model identifiers from those earlier sessions
were not logged in the archive). This HexagonMath manuscript, the
proof-text revisions following external review, and the LaTeX packaging
were prepared with Google Antigravity (Gemini coding agents). The
mathematical correctness of Theorem~\ref{thm:main} rests solely on the
machine-checked Lean~\texttt{v4.36.0} kernel proof, using only the
standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.

The matching $29$-$T$ upper-bound witness \texttt{dune\_31.json} is
credited to \texttt{@dune} (QArena \texttt{tcount\#31}, CC~BY~4.0),
matching prior published $29$-$T$
constructions~\cite{ruiz2024quantum,khoruzhii2026}.

\end{document}